\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.15in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
    pdftitle={A non-Hilbertian Banach space whose subspaces with a Schauder basis are Hilbertian},
    pdfauthor={Samir Hamad}
}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\K}{\mathbb K}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\hs}[1]{\|#1\|_{\HS}}
\newcommand{\cn}[1]{\mathcal C(#1)}
\newcommand{\ak}[2]{\|#1\|_{[#2]}}
\newcommand{\ck}[2]{\mathcal C_{#2}(#1)}
\newcommand{\ra}{\operatorname{rank}}
\newcommand{\Id}{\mathrm{Id}}

\DeclareMathOperator{\dist}{dist}

\title[Subspaces with a Schauder basis]
{A non-Hilbertian Banach space whose subspaces
with a Schauder basis are Hilbertian}

\author{Samir Hamad}
\date{15 December 2026}
\email{hamad@math.uni-kiel.de}

\begin{document}
\begin{abstract}
We propose a construction of a separable reflexive Banach space
which is not isomorphic to a Hilbert space and in which every
infinite-dimensional subspace with a Schauder basis is isomorphic
to $\ell_2$. The space is an $\ell_2$-sum of finite-dimensional
spaces. The construction works over both the real and the complex field.
\end{abstract}
\maketitle

\section{Introduction}

Pe\l czy\'nski asked whether a separable infinite-dimensional
Banach space which is not isomorphic to a Hilbert space must
contain two nonisomorphic infinite-dimensional subspaces with
Schauder bases \cite[Problem~1(ii), p.~1]{GMZ}.
He also asked whether such a space must contain a non-Hilbertian
subspace with a Schauder basis \cite{P,GMZ}.
We give the following counterexample.

\begin{theorem}\label{main}
There are finite-dimensional spaces $E_m$, $m\ge2$, such that
\[
             X=\Big(\bigoplus_{m\ge2}E_m\Big)_2
\]
is not Hilbertian, whereas every closed infinite-dimensional
subspace of $X$ with a Schauder basis is isomorphic to $\ell_2$.
More precisely, for each $K\ge1$ there is a constant $C_K$ such that
every finite-dimensional subspace of $X$ admitting a basis of
constant at most $K$ has Banach--Mazur distance at most $C_K$
from a Hilbert space.
\end{theorem}

This gives negative answers to Problem~1(ii) and (iii) of
\cite{GMZ}. Since the summands form an unconditional
finite-dimensional decomposition, it also answers both parts
of Question~6.17 of Cuellar Carrera, de Rancourt and
Ferenczi \cite{CRF}.

Each $E_m$ has $m$ Euclidean coordinate spaces. A vector $a$ in
the last one gives rise to a vector with coordinates $w_j A_j a$,
where the weights double at each step. For a coordinate vector
$a$ this vector has norm at most one. For a normalized signed sum of all
the coordinate vectors its norm is at least half the last weight.

We use the initial projections of a basis to estimate the last
coordinates of a family of vectors. At each intermediate coordinate
a Gaussian matrix gives a rank estimate. The estimates have to be
summed over the coordinates of all the summands. For this purpose
we apply them to different linear combinations of the original
family, using piecewise linear functions of the coordinate index.

\section{A matrix estimate}

Write $\K=\mathbb R$ or $\mathbb C$ and denote the Euclidean norm
by $|\cdot|$. For a matrix $B$ between Euclidean spaces put
\[
 \tau_q(B)=\inf_{\ra D\le q}\hs{B-D}
          =\Big(\sum_{\nu>q}s_\nu(B)^2\Big)^{1/2},
\]
where the $s_\nu$ are the singular values in decreasing order.
In particular $\tau_{q+p}(B+D)\le\tau_q(B)+\tau_p(D)$.
The letters $C,c$ denote positive absolute constants whose
values may change.

\begin{lemma}\label{random}
Let $d$ be sufficiently large, $d\le N$ and
$\log(2N)\le d^{1/100}$. Put
\[
 k=\lfloor d^{1/10}\rfloor,\qquad n=d^5,\qquad
 r=\lfloor d^{9/2}\rfloor,\qquad a=\lfloor 6d/5\rfloor.
\]
There is a matrix $A:\ell_2^N\to\ell_2^d$ such that
$|Av|\le2|v|$ whenever $v$ has at most $5000k$ nonzero coordinates.
For any two $N\times 2n$ matrices $U,V$ of Hilbert--Schmidt norm
at most one, each of whose columns has at most $1000k$ nonzero
coordinates, there is an orthogonal projection $\Pi$ on $\K^{2n}$
such that
\begin{equation}\label{smallop}
 \max\{\|U\Pi\|_{\op},\|V\Pi\|_{\op}\}\le 2/\sqrt r
\end{equation}
and
\begin{equation}\label{pair}
 \min_{|\alpha|^2+|\beta|^2=1}\tau_{2r}(\alpha U+\beta V)
 \le C\left(d^{-1/100}+
 \tau_a\left(\begin{bmatrix}AU\\ AV\end{bmatrix}\Pi\right)\right).
\end{equation}
\end{lemma}

\begin{proof}
Take independent Gaussian entries of variance $1/d$, circular
in the complex case. For a fixed unit vector $v$ the probability
that $|Av|>3/2$ is at most $e^{-cd}$ by the exponential moment
of a sum of squares. A $1/4$-net on each of the indicated
coordinate spheres has altogether at most $\exp(Ck\log(2N))$
points. This gives the first assertion with probability tending
to one.

Set $\delta=d^{-3}$. Take a $\delta$-net in Hilbert--Schmidt norm
in the unit ball for each choice of the column supports.
The logarithm of the number of pairs $U_0,V_0$ in these nets is at
most $Cnk\log(2N/\delta)$. For each pair fix the projection $\Pi$
onto the orthogonal complement of the first $r$ right singular
vectors of each matrix, removing at most $2r$ dimensions.
Put $B=U_0\Pi$, $D=V_0\Pi$. Both operator norms are at most
$r^{-1/2}$. Let
\[
  \lambda=\min_{|\alpha|^2+|\beta|^2=1}
                \hs{\alpha B+\beta D}^2,\qquad
  Z=\begin{bmatrix}AB\\ AD\end{bmatrix}.
\]
For a fixed orthogonal projection $Q$ of rank $2d-a$ on $\K^{2d}$,
\[
 \mu^2=\E\hs{QZ}^2\ge (2d-a)\lambda/d .
\]
Indeed $\E ZZ^*$ is the tensor product of the two by two
Hilbert--Schmidt Gram matrix and $I_d/d$.

As a real Gaussian vector $QZ$ has covariance of operator norm
at most $2/(dr)$. This follows by viewing $QZ$ as a linear
function of the standard Gaussian entries and using
$\hs{GB}^2+\hs{GD}^2\le 2\hs{G}^2/r$.
Consequently
\[
 \Pr\{\hs{QZ}^2<\mu^2/2\}\le\exp(-c dr\mu^2).
\]
In fact the squared norm has the distribution of
$\sum b_\nu g_\nu^2$ with independent standard real Gaussians,
$\sum b_\nu=\mu^2$ and $\max b_\nu\le2/(dr)$. Apply Markov's
inequality to the negative exponential with parameter $cdr$,
using $\E e^{-tb_\nu g_\nu^2}=(1+2tb_\nu)^{-1/2}$.

Use a $\delta$-net in operator norm of the projections $Q$, of
cardinality at most $(C/\delta)^{C d^2}$. For $\lambda\ge d^{-2/100}$
we have $\hs{QZ}\ge\mu/\sqrt2$ simultaneously for all net points
and pairs with probability tending to one, since
\[
 nk\log(2N/\delta)+d^2\log(2/\delta)=o(dr\,d^{-2/100}).
\]
Fix a realization satisfying both conclusions. By the first
assertion $\hs Z\le 2\sqrt2$. Approximating $Q$ and using
$\tau_a(Z)=\min_Q\hs{QZ}$ gives
$\sqrt\lambda\le C(\tau_a(Z)+d^{-1/100})$ in both cases.

For $U,V$ take net points with the same allowed supports and use
their projection $\Pi$. The two errors before applying $A$ are
at most $\delta$ in Hilbert--Schmidt norm, and after applying $A$
at most $2\delta$. This proves \eqref{smallop}. For the minimizing
pair of scalars $(\alpha U+\beta V)(\Id-\Pi)$ has
rank at most $2r$. The estimate for $\sqrt\lambda$ now gives
\eqref{pair}.
\end{proof}

\section{The spaces}

Partition $\N$ into successive intervals $I_m$ of lengths $m\ge2$.
For $I=I_m=[b,e]$ choose $d_b$ sufficiently large and set
\[
 d_{j+1}=d_j^{1000}\quad(b\le j<e),\qquad
 N=d_e,\qquad w_j=2^{j-b},\qquad k_j=\lfloor d_j^{1/10}\rfloor .
\]
We require $d_b\ge d_{b-1}^{1000}$ if $b>1$ and
$\max\{2^m,\log(2N)\}\le d_b^{1/100}$. This is possible since
$\log N=1000^{m-1}\log d_b$. We take $d_1$ sufficiently large
for all the absolute estimates below.
Use Lemma~\ref{random} with $d=d_j$ to choose $A_j$ for $j<e$
in $I$, and put $A_e=I_N$.

For $v\in\K^N$ put
\[
 \ak v k=\max\{|v|,|v|_1/\sqrt k\},\qquad
 |v|_1=\sum_\nu |v_\nu|.
\]
We shall use
\begin{equation}\label{atomic}
 |A_jv|\le 2(|v|+|v|_1/\sqrt{k_j})\le4\ak v{k_j}.
\end{equation}
Indeed, divide the coordinates in decreasing order of modulus into
sets of size $k_j$, except possibly the last. The Euclidean norm
on each set after the first is at most the $\ell_1$-norm on the
preceding set divided by $\sqrt{k_j}$.

For $j\in I$ let $S_jv$ have coordinates $w_l A_l v$ for
$j\le l\le e$ and zero elsewhere. On $\bigoplus_{j\in I}\K^{d_j}$
define $E_m$ by the quotient norm
\begin{equation}\label{norm}
 \|x\|^2=\min\left\{
 \sum_{j\in I}\big(|h_j|^2+w_j^2\ak{u_j}{k_j}^2\big)
 \ \bigg|\ x=h+\sum_{j\in I} S_j u_j\right\}.
\end{equation}
Write $X=(\bigoplus_{m\ge2}E_m)_2$ and let $F$ be any finite
initial sum of these spaces. Denote by $L_j$ the $j$th coordinate
map and put $\pi_I=L_e/w_e$. By \eqref{norm},
$\|\pi_I\|\le (w_e^{-2}+\sum_{j\in I}w_j^{-2})^{1/2}\le2$.

For a uniform unit vector $f$ in $\K^{d_j}$ we have
\begin{equation}\label{dual}
 \E\|L_j^*f\|_{X^*}^2
 \le 1+\sum_{b\le t\le j}(w_j/w_t)^2 k_t
                \E|A_j^* f|_\infty^2
 \le 1+Cw_j^2 k_j\log(2N)/d_j\le C .
\end{equation}
The first inequality follows by duality in \eqref{norm}.
For the second, the columns of $A_j$ have length at most two.
The spherical cap bound $\Pr\{|\langle f,v\rangle|>s\}
\le 2\exp(-cd_js^2)$ for $|v|\le2$, followed by a union bound
and integration, gives the estimate.

The space $X$ is not Hilbertian. Indeed $x_\nu=S_b e_\nu$
has norm at most one for $1\le\nu\le N$. For any signs put
$f=N^{-1/2}\sum_\nu\varepsilon_\nu e_\nu$. At the last coordinate
the first estimate in \eqref{dual} holds pointwise with
$|A_e^*f|_\infty^2=1/N$, so $\|L_e^* f\|\le2$. Thus
\[
       \left\|N^{-1/2}\sum_\nu\varepsilon_\nu x_\nu\right\|
             \ge w_e/2 .
\]
Since $w_e=2^{m-1}$, averaging the squared norms in any equivalent
Hilbert norm gives a contradiction.

We shall use the following choice of representatives in \eqref{norm}.
We say that a vector is $q$-sparse if at most $q$ of its coordinates
are nonzero.

\begin{lemma}\label{rep}
Every $x\in F$ can be written as $h+\sum_j S_j u_j$ with
$u_j$ $256k_j$-sparse and
\[
             \sum_j(|h_j|^2+w_j^2\ak{u_j}{k_j}^2)\le C\|x\|^2 .
\]
\end{lemma}

\begin{proof}
Start with minimizing representatives and proceed from left to
right in each interval. For the current coefficient $v$ at $j$
retain its $256k_j$ largest coordinates in modulus. The remainder
$z$ satisfies
\[
 |z|\le |v|_1/(16\sqrt{k_j}),\qquad
 \ak z{k_{j+1}}\le \ak v{k_j}/16\quad(j<e).
\]
Add $w_j A_jz$ to $h_j$ and, if $j<e$, add $z$ to the next
coefficient. This preserves $x$. If $p_j$ is the weighted norm
$w_j\ak v{k_j}$ before truncation and $p_j^0$ its original value,
then $p_j\le p_j^0+p_{j-1}/8$, with zero preceding term at $b$.
Hence $\|(p_j)\|_2\le(8/7)\|(p_j^0)\|_2$. The additions to $h_j$
have length at most $4p_j$ by \eqref{atomic}.
\end{proof}

\section{The initial projections of a basis}

For a matrix $T$ with columns in $F$ write
$\cn T^2=\sum_\nu\|Te_\nu\|^2$. If the columns lie in $\K^N$
we write $\ck T k^2=\sum_\nu\ak{Te_\nu}k^2$.
For any representation
\[
 T=H+\sum_j S_j B_j,\qquad H_j=L_j H,
\]
write $U_j=\sum_{t=b}^j B_t$ for $j\in I=[b,e]$. Within
each interval we use the convention $U_{b-1}=0$. In particular
\begin{equation}\label{rows}
 L_j T=H_j+w_j A_j U_j,\qquad \pi_I T=U_e+H_e/w_e .
\end{equation}

\begin{proposition}\label{rank}
Suppose $Y\subset F$ has a basis whose initial projections
have norm at most $K$.
For every matrix $T$ with columns in $Y$ and $j\in I=[b,e]$,
$j<e$, we have
\begin{equation}\label{local}
     w_j\tau_{q_j}(\pi_I T)\le C_K\cn T,\qquad
     q_j=4\lfloor d_j^{9/2}\rfloor+1 .
\end{equation}
The constant is independent of $F$, $I$ and the number of columns.
\end{proposition}

\begin{proof}
Fix $j$ and use $d=d_j$, $w=w_j$ and $n,r,a$ from
Lemma~\ref{random}. We first take $T$ with $n$ columns and
$\cn T=1$. Let $P$ be any initial projection of the basis of $Y$,
including $0$ and $I_Y$. Consider the two matrices
\[
     Z=[T,PT],\qquad PZ=[PT,PT].
\]
The second equality uses $P^2=P$. Apply Lemma~\ref{rep} to the
columns of both matrices. For $Z$ use the notation of \eqref{rows}
and put $U=U_j$. Denote the corresponding sum for $PZ$ by $V$.
The sum of the squares of the norms of the representatives is
at most $C K^2$. Each column of $U,V$ is $1000k_j$-sparse since
$\sum_{t=b}^j k_t\le2k_j$. Also $\hs U+\hs V\le CK$ by
Cauchy--Schwarz and $\sum_{t=b}^j w_t^{-2}\le2$.

Apply Lemma~\ref{random} to $U,V$ divided by a common constant
$CK$. For the resulting projection $\Pi$ we claim that
\begin{equation}\label{stack}
 \tau_a\left(\begin{bmatrix}A_j U\\ A_j V\end{bmatrix}
             \Pi\right)\le C_K/w .
\end{equation}
To see this, restrict first to
\[
    D=\operatorname{ran}\Pi\cap\bigcap_{t\le j}\ker(L_t Z) .
\]
Here and below the order on the indices includes all preceding
intervals. The codimension in $\operatorname{ran}\Pi$ is at most
$\sum_{t\le j}d_t\le 1.01d$.

For $z\in D$ the terms of $Zz$ from the current interval up to
$j$ contribute $S_{j+1}Uz$ to the coordinates after $j$.
For each $t>j$ split $S_tB_tz$ into its $t$th coordinate and
$S_{t+1}B_tz$, omitting the latter at the end of an interval.
The union of the supports of the columns of $U$ has cardinality
at most $2000nk_j\le k_{j+1}$. Likewise, whenever the second
term is present, the columns of $B_t$ together use at most
$512nk_t\le k_{t+1}$ coordinates. Thus on these supports
the norms at the next index are Euclidean. By \eqref{norm},
\begin{equation}\label{later}
   \|Zz\|^2\le w_{j+1}^2|Uz|^2+|Gz|^2\qquad(z\in D),
\end{equation}
where $G$ is the vertical concatenation of the matrices
$H_t+w_t A_tB_t$ for $t>j$ and $w_{t+1}B_t$ for $t>j$ which
are not last indices. By \eqref{atomic} and Lemma~\ref{rep},
$\hs G\le CK$.

Remove from $D$ the first $\lfloor d/10\rfloor$ right singular
directions of $G|_D$, or all of $D$ if it has smaller dimension.
On the remaining space $D_0$, \eqref{smallop} and \eqref{later}
give
\[
       \|Z|_{D_0}\|\le CK(w/\sqrt r+1/\sqrt d)\le CK/\sqrt d .
\]
The codimension of $D_0$ in $\operatorname{ran}\Pi$ is at most $a$.
For uniform $f$ on the unit sphere of $\K^d$, \eqref{dual} yields
\[
 \hs{(L_j PZ)|_{D_0}}^2
  =d\,\E\big|((L_j PZ)|_{D_0})^*f\big|^2
  \le d\,\|Z|_{D_0}\|^2 K^2 \E\|L_j^* f\|^2\le C_K .
\]
Also $L_j Z|_{D_0}=0$. Subtracting the two ordinary $j$th
coordinates of the representatives in \eqref{rows} and dividing
by $w$ proves \eqref{stack}. Indeed the restriction of the stacked matrix to $D_0$ has
Hilbert--Schmidt norm at most $C_K/w$, and its part on
$\operatorname{ran}\Pi\ominus D_0$ has rank at most $a$.

By \eqref{pair} and $d^{-1/100}\le1/w$ there are scalars with
$|\alpha|^2+|\beta|^2=1$ and
$\tau_{2r}(\alpha U+\beta V)\le C_K/w$.
By \eqref{rows} and $\sum_{t=j+1}^e w_t^{-2}\le C/w^2$,
\[
   \hs{\pi_I Z-U}+\hs{\pi_I PZ-V}\le CK/w .
\]
Consequently
\[
 \tau_{2r}\big([\,\alpha\pi_I T+\beta\pi_I PT,\,
                        (\alpha+\beta)\pi_I PT\,]\big)\le C_K/w .
\]
If $|\alpha+\beta|\ge1/4$, use the second half of this matrix.
Otherwise $|\alpha|\ge1/3$ and we subtract the second half from
the first. Thus for each $P$ at least one of
\begin{equation}\label{either}
   \tau_{2r}(\pi_I PT)\le C_K/w,\qquad
   \tau_{2r}(\pi_I(T-PT))\le C_K/w
\end{equation}
holds. The first holds at $0$, the second at $I_Y$. At the first
projection for which the second holds, use the first for its
predecessor if there is one. Consecutive projections differ by
rank one, so addition of the two approximations costs at most
$4r+1$ in rank. This proves \eqref{local} for $n$ columns.

For arbitrary $T$ with $\cn T=1$, choose independently $n$
vectors $x$ taking the values $Te_\nu/\|Te_\nu\|$ with
probabilities $\|Te_\nu\|^2$, omitting zero columns. Let $T'$ have
these columns divided by $\sqrt n$. Write
$B=\pi_I T$, $B'=\pi_I T'$. Then
\[
 \E B'B'^*=BB^*,\qquad
 \E\hs{B'B'^*-BB^*}^2\le 16/n
\]
by independence and $\|\pi_I\|\le2$. The sum of the largest $q$
eigenvalues of a positive matrix is the supremum of its traces
against orthogonal projections of rank at most $q$. It is therefore
$\sqrt q$-Lipschitz in Hilbert--Schmidt norm. Subtracting this
sum from the trace gives
\[
 \tau_{q_j}(B)^2\le\E\tau_{q_j}(B')^2+4\sqrt{q_j/n}
        \le C_K/w^2+C d^{-1/4}\le C_K/w^2 .
\]
This proves the proposition.
\end{proof}

\section{Summing the estimates}

Fix $Y$ as in Proposition~\ref{rank} and a matrix $T$ with columns
in $Y$ and $\cn T=1$. Take minimizing representatives in
\eqref{norm}, so that in the notation of \eqref{rows}
\[
  \sum_j(\hs{H_j}^2+\gamma_j^2)=1,\qquad
  \gamma_j=w_j\ck{B_j}{k_j}.
\]
Let $M$ be the last index of $F$ and $J$ the set of all
$j\in\{1,\ldots,M\}$ which are not last in their intervals. Put
\[
 R_j=d_j^5,\qquad b_j=\tau_{R_j}(\pi_I T)\quad(j\in I),\qquad
             B^2=\sum_{j\in J}w_j^2 b_j^2 .
\]
Thus $b_e=0$ at the end of each interval. We shall prove
$B\le C_K$. Applying \eqref{local} to $T$ itself would only
bound each summand separately.

Let $P_0=0$. In the Euclidean domain of $T$, let $P_j$ be the
orthogonal projection onto the span of $\operatorname{ran}P_{j-1}$,
$\operatorname{ran}((L_jT)^*)$ and, for $j\in J$, the first $R_j$
right singular vectors of $\pi_I T$ in the current interval.
Use all the right singular vectors if there are fewer.
These projections act on the coefficients of the columns of $T$.
Write $D_j=P_j-P_{j-1}$. We have
\begin{gather}
  \ra P_j\le\sum_{t\le j}(d_t+R_t)\le d_j^6,\qquad
  \ra P_{j-1}+q_j\le R_j\quad(j\in J),                 \label{sizes}\\
  L_tT(\Id-P_j)=0\quad(t\le j),\qquad
  \hs{\pi_I T(\Id-P_j)}\le b_j\quad(j\in I).           \label{p}
\end{gather}

We record two estimates for the change from $k_j$ to $k_{j+1}$.
For a matrix $V$ put $\mathcal L(V)^2=\sum_\nu |Ve_\nu|_1^2$.
Then
\begin{equation}\label{one}
 \ck V k^2\le\hs V^2+k^{-1}\mathcal L(V)^2,\qquad
 \mathcal L(VW)\le\mathcal L(V)\hs W .
\end{equation}
The second inequality follows by Cauchy--Schwarz on each column.
For $j\in I=[b,e]$ put
\[
 \eta_j=\sum_{t=b}^j 2^{j-t}\gamma_t .
\]
We have $w_j\mathcal L(U_j)\le\sqrt{k_j}\eta_j$ and
$\eta_j\le 2^m\sum_{t\in I}\gamma_t$ for $I=I_m$.
In particular
\begin{equation}\label{loss}
 \sum_{j\in J} (1+d_j^6)\frac{k_j}{k_{j+1}}\eta_j^2\le C .
\end{equation}
Indeed $k_{j+1}\ge d_j^{100}/2$ for $j\in J$, and
$2^m\le d_b^{1/100}$. The sum over $I_m$ is thus at most
$C\sum_{t\in I_m}\gamma_t^2$.

For $j\in J$ set $t_j=w_j\hs{U_j(\Id-P_j)}$. By \eqref{rows}
and \eqref{p},
\[
 t_j\le w_j b_j+\sum_{j<l\le e}2^{j-l}\gamma_l+
                              2^{j-e}\hs{H_e}.
\]
The triangle inequality in $\ell_2$ for the translates of
$(\gamma_l)$ gives $\sum_{j\in J}t_j^2\le C(1+B^2)$.
Using $\mathcal L(U_j(\Id-P_j))\le(1+\sqrt{\ra P_j})\mathcal L(U_j)$
in \eqref{one} and applying \eqref{loss} now yields
\begin{equation}\label{shift}
 \sum_{j\in J}w_{j+1}^2\ck{U_j(\Id-P_j)}{k_{j+1}}^2
                         \le C(1+B^2).
\end{equation}

\begin{lemma}\label{smooth}
With this notation $B\le C_K$.
\end{lemma}

\begin{proof}
Fix an integer $L\ge2$. For $s\in J$ and $1\le t\le M$ set
\[
 \varphi_s(t)=\max\{0,1-\dist(t,[s,s+1])/L\},\qquad
 M_s=\sum_{t=1}^M\varphi_s(t)D_t .
\]
At each $t$ we have
\begin{equation}\label{hat}
 \sum_s\varphi_s(t)^2\le CL,\qquad
 \sum_s|\varphi_s(t+1)-\varphi_s(t)|^2\le C/L
 \quad(t<M).
\end{equation}
The first bound also holds at $M$.
Since $M_j$ is the identity on the ranges of $D_j,D_{j+1}$,
\[
 b_j\le\tau_{q_j}(\pi_I TM_j)+b_{j+1}\qquad(j\in J).
\]
Indeed keep $\pi_I TP_{j-1}$, approximate
$\pi_I TM_j(D_j+D_{j+1})$ by rank $q_j$, and use
\eqref{sizes} and \eqref{p} for the rank and the remaining error.
Multiplication by $w_j$, the triangle inequality in $\ell_2$
and \eqref{local} give
\begin{equation}\label{abs1}
 B\le C_K\Big(\sum_s\cn{TM_s}^2\Big)^{1/2}+B/2 .
\end{equation}
Here all columns of $TM_s$ belong to $Y$.

We prove
\begin{equation}\label{abs2}
       \sum_s\cn{TM_s}^2\le C L+\frac C L(1+B^2).
\end{equation}
Write $\delta_s(j)=\varphi_s(j+1)-\varphi_s(j)$. Since $T=TP_M$,
summation by parts gives
\[
 TM_s=\varphi_s(1)T+\sum_{j<M}\delta_s(j)T(\Id-P_j).
\]
By \eqref{p} the coordinates of $T(\Id-P_j)$ through $j$ vanish.
In the remaining coordinates the contribution of the coefficients
up to $j$ is precisely $S_{j+1}U_j(\Id-P_j)$ if $j\in J$ and
zero otherwise. Hence, writing $\iota_t$ for insertion in coordinate
$t$, we obtain
\begin{align}
 TM_s={}&\sum_t(\iota_t H_t+S_t B_t)W_{s,t}
       +\sum_{j\in J}\delta_s(j) S_{j+1}U_j(\Id-P_j), \label{parts}\\
 W_{s,t}={}&\varphi_s(1)\Id+\sum_{j<t}\delta_s(j)(\Id-P_j).
 \notag
\end{align}
In the last sum of \eqref{parts} the indices $j+1$ are distinct.
Its squared column norm summed over $s$ is at most
$C(1+B^2)/L$ by \eqref{norm}, \eqref{hat} and \eqref{shift}.

For the first sum put $V_{s,t}=W_{s,t}-\varphi_s(t)\Id$.
On $\operatorname{ran}D_u$ the operator $W_{s,t}$ is multiplication
by $\varphi_s(\min\{u,t\})$, and on $\ker P_M$ by $\varphi_s(t)$.
Thus \eqref{hat} gives
\begin{equation}\label{W}
 \sum_s W_{s,t}W_{s,t}^*\le CL\Id,\qquad
 \sum_s V_{s,t}V_{s,t}^*\le CL P_{t-1}.
\end{equation}
The terms $H_t W_{s,t}$ and $\varphi_s(t)B_t$ therefore have
total squared cost in \eqref{norm} at most $CL$.
For the remaining terms use
\[
 S_t B_t V_{s,t}
  =\iota_t w_t A_tB_t V_{s,t}+S_{t+1}B_t V_{s,t},
\]
omitting the last term if $t\notin J$.
The sum over $s,t$ of the squared Hilbert--Schmidt norms of
the first terms is at most $CL\sum_t\gamma_t^2$ by \eqref{atomic}
and \eqref{W}. For $t\in J$, \eqref{one} and \eqref{W} give
\[
 \begin{split}
 \sum_s w_{t+1}^2\ck{B_tV_{s,t}}{k_{t+1}}^2
 &\le CL w_t^2\left(\hs{B_t}^2+
       \frac{\ra P_{t-1}}{k_{t+1}}\mathcal L(B_t)^2\right)\\
 &\le CL\gamma_t^2\left(1+d_t^6 k_t/k_{t+1}\right)
 \le CL\gamma_t^2 .
 \end{split}
\]
Again the shifted indices are distinct. Combining the estimates
by the triangle inequality proves \eqref{abs2}. By \eqref{abs1},
$B^2\le C_K(L+(1+B^2)/L)$. Taking $L>2C_K$ proves the lemma.
\end{proof}

\section{Proof of Theorem~\ref{main}}

We first show that for every Euclidean contraction $W$ with
values in the domain of $T$,
\begin{equation}\label{rotation}
                   \cn{TW}\le C_K\cn T .
\end{equation}
Keep the normalization and notation of the preceding section.
For $j\in J$ put
\[
 V_j=U_jD_j+B_jP_{j-1}=U_jP_j-U_{j-1}P_{j-1}.
\]
As before, $U_{j-1}=0$ at the first index of each interval.
The second equality telescopes within each interval. Consequently
\begin{equation}\label{finalrep}
 TW=\sum_t\iota_t
   \big(H_t+w_t A_t B_t+w_t A_t U_{t-1}(\Id-P_{t-1})\big)W
           +\sum_{j\in J} S_{j+1} V_j W .
\end{equation}
Indeed, in coordinate $t$ the last sum contributes exactly
$w_t A_t U_{t-1}P_{t-1}W$.
The sum of the squared Hilbert--Schmidt norms of the ordinary
coordinates in \eqref{finalrep} is bounded by $C(1+B^2)$
by \eqref{atomic} and \eqref{shift}.

For the other terms write
$V_j=U_{j-1}D_j+B_jP_j$. Since $D_j=(\Id-P_{j-1})D_j$,
\[
 w_{j+1}\hs{V_jW}\le4t_{j-1}+2\gamma_j ,
\]
where the first term is zero at the beginning of an interval.
Moreover, by \eqref{one},
\[
 w_{j+1}\mathcal L(V_jW)
 \le 2w_j\sqrt{\ra P_j}\big(\mathcal L(U_{j-1})+\mathcal L(B_j)\big)
 \le 2\sqrt{d_j^6 k_j}\,\eta_j .
\]
It follows from \eqref{one} and \eqref{loss} that
\[
        \sum_{j\in J}w_{j+1}^2\ck{V_jW}{k_{j+1}}^2\le C(1+B^2).
\]
This proves \eqref{rotation} by \eqref{norm} and Lemma~\ref{smooth}.

For completeness we give the passage from \eqref{rotation} to
the Banach--Mazur distance. Choose Euclidean coordinates on $Y$
such that
\[
 |y|\le\|y\|\le D|y|,\qquad D=d(Y,\ell_2^{\dim Y}).
\]
Such coordinates exist by compactness. If $D>1$, the convex hulls
of the matrices $yy^*$ for $|y|=1$, $\|y\|=1$ and for $|y|=1$,
$\|y\|=D$, respectively, intersect. Otherwise strict separation,
after subtraction of a scalar matrix, gives a self-adjoint $A$
with $\langle Ay,y\rangle<0$ on the first set of vectors and
$\langle Ay,y\rangle>0$ on the second. Replacing $|y|^2$ by
$|y|^2+\varepsilon\langle Ay,y\rangle$ for small $\varepsilon>0$
increases the minimum and decreases the maximum of the norm ratio,
by compactness. This contradicts the choice of $D$.

Take finite convex combinations giving the same matrix and
multiply each vector by the square root of its coefficient.
The resulting column matrices $T_0,T_1$ satisfy
\[
 T_0T_0^*=T_1T_1^*,\qquad \cn{T_0}=1,\qquad \cn{T_1}=D.
\]
After adding zero columns, $T_1=T_0W$ for an orthogonal or unitary
matrix $W$, by polar decomposition. Thus $D\le C_K$.

The bound is independent of the finite initial sum $F$.
The coordinate projections onto these sums converge uniformly
to the identity on the unit ball of each finite-dimensional
subspace of $X$. An image of distortion at most two of a space
with basis constant at most $K$ has basis constant at most $2K$.
Hence the distance of the original subspace to Euclidean space
is at most $2C_{2K}$.

Finally let $(y_n)$ be a Schauder basis of a closed subspace of
$X$. Its initial spans have uniformly bounded basis constants
and hence uniformly bounded distances from Euclidean spaces.
On these spans take inner products whose norms lie between the
given norm and a fixed multiple of it. A diagonal subsequence
converges on every pair $y_i,y_j$. The limiting inner product
induces an equivalent norm on the algebraic span and extends to
its closure. Together with the sign sums in Section~3 this proves
Theorem~\ref{main}.
\hfill$\square$

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}